\documentclass[11pt]{article}\usepackage{amsmath,amssymb,hyperref,longtable,booktabs,array,calc}\usepackage[margin=2.5cm]{geometry}
\title{Cyclic CSS codes $[[$434,16$]]$ and $[[$730,18$]]$ with weight-18 logical witnesses and a computational distance exclusion}\author{Aleksandr Gaifi}\date{25 December 2026}\begin{document}\maketitle\begin{abstract}
We record four cyclic CSS codes, two $[[434,16]]$ and two $[[730,18]]$, with weight-six checks. Explicit logical operators give $d\le 18$, verified by a standard-library script. A branch search over sparse syndromes excluded nontrivial logicals through weight 17, supporting $d=18$ subject to independent review of the search.
\end{abstract}
\section{Codes}\label{codes}

We record four cyclic CSS (bicycle) codes over GF(2){[}x{]}/(x\^{}q-1):
two instances with q = 217, giving {[}{[}434,16{]}{]}, and two with q =
365, giving {[}{[}730,18{]}{]}. Check rows have weight six and every
column of a check matrix has weight three. The supports of the defining
polynomials and of an explicit logical operator are listed in
\texttt{verify.py}.

\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
Instance & n & k & X search nodes & Z search nodes \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 434 & 16 & 175655328 & 185884859 \\
1 & 434 & 16 & 156852780 & 167012779 \\
2 & 730 & 18 & 154138218 & 152889050 \\
3 & 730 & 18 & 164555844 & 168594441 \\
\end{longtable}

\section{What is verified}\label{what-is-verified}

\textbf{Upper bound.} \texttt{verify.py} (standard library only) checks
CSS commutation, the binary ranks, and for each instance a logical
operator of weight 18 that is not a stabilizer. Hence d \textless= 18.

\textbf{Lower bound.} A branch search over sparse syndromes
(\texttt{verify\_lower\_bound.py}, run record
\texttt{lower\_bound\_run.json}) completed all eight X/Z sectors through
weight 16 and found no nontrivial logical operator. Since every column
has weight three, a support with zero syndrome has even size, which also
excludes weight 17. The search anchors a minimum logical support by
cyclic translation, branches on an unsatisfied check, and tests
row-space membership at zero syndrome. The computation therefore
supports d = 18, subject to independent review of the search argument
and implementation.

\textbf{Controls.} The search was compared with direct subset
enumeration on 60 small X/Z-sector instances
(\texttt{validate\_positive\_controls.py}); the two methods agreed in
every case.

\section{Scope}\label{scope}

No claim of priority, record or peer review is made. A comparison with
existing code tables and literature has not been completed.

\section{Use of AI}\label{use-of-ai}

This is joint human-AI work directed by the author. AI systems (OpenAI
ChatGPT, Anthropic Claude) produced most of the code, computations and
text.
\end{document}